\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
  urlcolor=MidnightBlue,pdfauthor={Yihan Zhu},
  pdftitle={Exceptional primes for sign-weighted vertical Sato--Tate}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\B}{\mathcal B}
\newcommand{\PP}{\mathcal P}
\newcommand{\UU}{\mathcal U}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}{\mathop{\mathbb E}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexpre}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\SL}{SL}

\title[Exceptional primes for sign-weighted vertical Sato--Tate]
{Exceptional primes for sign-weighted vertical Sato--Tate\\ in the height family of elliptic curves}
\author{Yihan Zhu}
\date{1 January 2027}
\begin{document}
\begin{abstract}
Give each elliptic curve over $\Q$ of naive height less than $X$ a
sign, fixed as the prime varies. For fixed $\delta,\eps>0$ and
$Y=Y(X)\to\infty$, the signed normalized Frobenius traces have interval
discrepancy at most $\eps$ from the Sato--Tate law except at
$O(\eps^{-2})$ primes in the entire range $Y\le p\le X^{2/3-\delta}$,
once $X$ is sufficiently large. This bound is uniform over the signs,
including global root numbers, and has optimal order for arbitrary signs.
We prove two-prime equidistribution on the unrestricted coefficient box
using quadratic twists and the Type~I stratification of Fouvry, Kowalski,
Michel and Sawin. A Gram matrix estimate then controls the exceptional
set. We also give a quantitative mean-square bound up to $o(X^{1/2})$.
\end{abstract}
\maketitle

\section{The question and the results}

At one chosen prime we can make every nonzero trace positive by
attaching a suitable sign to each curve. How many primes can one assignment
distort? The answer depends on how closely the trace distributions at
different primes interact when the curves vary. We show that pairwise
equidistribution over a box of equations already gives a sharp bound on
the number of exceptional primes, even after restricting the curves to a
dense subfamily.

We use the unique short integral representative
\[
 E_{a,b}\colon y^2=x^3+ax+b,\qquad
 D(a,b)=4a^3+27b^2\ne0,\qquad
 r^4\nmid a\ \text{or}\ r^6\nmid b\quad(\text{all primes }r) .
\]
Write $\E_h(X)$ for the resulting set of $\Q$-isomorphism classes with
$H(E)=\max(4|a|^3,27b^2)<X$ and $N_X=\#\E_h(X)$. For $p\ge5$ this
representative is minimal at $p$. Indeed, a decrease in the discriminant
valuation would require $p^4\mid c_4=-48a$ and $p^6\mid c_6=-864b$, which
primitivity excludes. Thus $p$ is good exactly when $p\nmid D(a,b)$.
At a good prime set
\[
 t_{p,E}=\frac{p+1-\#E(\F_p)}{2\sqrt p},\qquad
 d\mu(t)=\frac{2}{\pi}\sqrt{1-t^2}\,dt\quad(-1\le t\le1).
\]
Hasse's bound gives $|t_{p,E}|\le1$. Given
$s=s_X\colon\E_h(X)\to\{-1,1\}$, define
\begin{equation}\label{eq:nu}
 \nu_{p,s}=\frac{1}{N_X}\sum_{\substack{E\in\E_h(X)\\p\ {\rm good}}}
       \delta_{s(E)t_{p,E}},\qquad
 \Delta_{p,s}=\sup_{I\subset[-1,1]}|\nu_{p,s}(I)-\mu(I)| ,
\end{equation}
where $I$ runs over intervals, with either convention at each endpoint.
The denominator counts \emph{all} curves. The assignment can depend on
$X$ and on the set of primes under consideration, and must be the same
at each prime of that set.

\begin{thm}[Exceptional primes]\label{th:main}
Fix $0<\delta<2/3$, $0<\eps\le1$ and $Y=Y(X)\to\infty$. For all
sufficiently large $X$,
\begin{equation}\label{eq:main}
 \sup_s\#\{p\text{ prime}:Y\le p\le X^{2/3-\delta},\
                  \Delta_{p,s}>\eps\}\ll \eps^{-2}.
\end{equation}
The implied constant is absolute. The threshold for $X$ can depend on
$\delta,\eps$ and $Y$. The same conclusion holds for any subfamily of
cardinality at least $\rho N_X$ with its own normalization, with the
constant multiplied by $\rho^{-1}$ for fixed $0<\rho\le1$.
\end{thm}

For any sets $\PP_X$ of primes in this range with $\#\PP_X\to\infty$,
the proportion with $\Delta_{p,s}>\eps$ tends to zero uniformly in $s$.
In particular this holds in $[Q,2Q]$ for $Q\to\infty$ and
$Q\le X^{2/3-\delta}$, by reducing $\delta$ slightly and using the prime
number theorem. The exceptional primes may depend on $s$.

\begin{thm}[Sharpness]\label{th:sharp}
There exist absolute constants $c>0$ and $\eps_0>0$ with the following
property. If $\PP_X$ is as above, for every fixed $0<\eps<\eps_0$ and
all sufficiently large $X$ there is a single assignment $s_X$ for which
at least $c\eps^{-2}$ primes in $\PP_X$ satisfy $\Delta_{p,s_X}>\eps$.
\end{thm}

For an explicit estimate put $A=\lceil(X/4)^{1/3}\rceil-1$,
$B=\lceil(X/27)^{1/2}\rceil-1$ and $N=2B+1$. We always take $X$ large
enough that $A,B\ge1$. The strict height box is
$\B=[-A,A]\times[-B,B]\cap\Z^2$, of cardinality $L=(2A+1)N$.

\begin{thm}[Quantitative estimate]\label{th:quant}
Let $5\le Y\le Z$ and let $\PP\subset[Y,Z]$ be any nonempty set of
$m$ primes. Uniformly in $s$,
\begin{equation}\label{eq:quant}
 \left(\frac1m\sum_{p\in\PP}\Delta_{p,s}^2\right)^{1/2}
 \ll \frac1{\sqrt m}+\left(\frac1Y+\frac ZN\right)^{1/4}
      +\frac1A .
\end{equation}
For a subfamily of size at least $\rho N_X$ the right side may be
multiplied by $\rho^{-1}$.
\end{thm}

\subsection{Relation to earlier work}
Jeong, Oh and Yang \cite[Conjecture~1]{JOY} ask for convergence with
$s(E)$ the global root number for every $p=p(X)\to\infty$ satisfying
$p=o(X^{1/3})$, in both the height and conductor orderings. Their
Proposition~3.2 treats the unsigned height family, Theorem~3.3 gives a
criterion involving root-number sums within reduction classes, and
Theorem~3.4 handles a positive-density subfamily for $p\equiv1\bmod4$
and $p\le X^{1/3-\delta}$. Theorem~\ref{th:main} applies to the entire
height family with a bounded exceptional set for each fixed tolerance.
It leaves open their pointwise root-number question, the conductor
ordering, and the lower-order asymmetry in their Conjecture~2.
Indeed, taking $s(E)$ to be the sign of a nonzero trace at a prescribed
prime $p_0$ of good reduction and choosing the remaining signs
arbitrarily gives $\nu_{p_0,s}([-1,0))=0$. This example concerns
arbitrary signs only.

Banks and Shparlinski \cite{BS} and Baier and Zhao \cite{BZ} study
horizontal averages in coefficient boxes. Two-prime counts already
occur in \cite[\S7, (7.9)]{BZ} for a common positive trace interval. A closer
precedent for our mixed moments is Baier and Prabhu
\cite[Lemma~4.2 and Theorem~5.1, (35)]{BP}. For fixed $k,j\ge1$, take
$n=p^kq^j$ there. On $(abD,pq)=1$ their normalized coefficient is the
product of the degree-$k$ and degree-$j$ Chebyshev tests at $p$ and
$q$. Their complete mean factors, and the error after division by $L$
is
\[
 \ll_{k,j,\xi}(pq)^{1/2+\xi}(A^{-1}+B^{-1})\qquad(\xi>0).
\]
The complete local means tend to zero by Lemma~\ref{lem:twist}
(the omission of $b=0$ costs $O(1/p)$ at $p$). In the box,
removing the restrictions on $ab$ costs $O(1/p+1/q+1/A+1/B)$.
This already gives decay for $p,q\le X^{1/3-\delta}$ as both primes
grow, by taking $\xi$ small enough.

Cho and Jeong \cite[Theorems~1.4--1.5]{CJ} count simultaneous prescribed
traces under a product restriction $pq\le X^{1/3-\xi}$ in their
primitive height family. Pai, Sinha and Thakkar
\cite[Lemma~19 and Proposition~22(iii)]{PST} give approximate
independence of angular tests by counting residue classes in boxes.
For thin parameter sets see de la Bret\`eche, Sha, Shparlinski and
Voloch \cite{BSSV}. Xi \cite[Theorem~1.4]{Xi} obtains vertical
equidistribution for product sets over one prime field. A related
large-sieve transfer appears in Pineda Montoya
\cite[Theorem~D and Lemma~5.1]{PM} for integral $j$-invariants and
squarefree traces. Section~\ref{sec:sieve} records the consequences
of the prime-denominator sieve here.

Our aim is uniformity for \emph{each} pair of distinct primes up to
$X^{2/3-\delta}$ and a bound on the total number of exceptions
uniform over all sign assignments fixed across the primes. For large products we adapt the shift
argument of Fouvry, Kowalski, Michel and Sawin
\cite[Proposition~7.1(1) and \S7.2]{FKMS} and use their prime-field
stratification \cite[Proposition~1.6]{FKMS}. Combining local strata
by the Chinese remainder theorem also occurs in Pouly
\cite[\S3, (3.4)--(3.6)]{Pouly} for Kloosterman sums. Here quadratic
twisting provides multipliers of bounded multiplicity, and a common
grid controls the two local correlations even for unequal primes.

\section{The coefficient box and the local estimate}\label{sec:local}
Scaling $x$ and $y$ by the second and third powers of a rational number
relates any two short models of the same curve. Clearing denominators
and removing simultaneous fourth and sixth powers gives the asserted
unique representative. We need only $N_X\asymp L$. For a direct lower
bound, take $1\le a\le A$, $1\le b\le B$ and omit all $a$ divisible
by a fourth power $d^4$, $d\ge2$. The discarded fraction is at most
$\sum_{d\ge2}d^{-4}\le\frac14\sum_{d\ge2}(1/(d-1)-1/d)=1/4$.
The remaining pairs are primitive and $D>0$. Also
\begin{equation}\label{eq:bad}
 L^{-1}\#\{(a,b)\in\B:p\mid D(a,b)\}\le 2/p+2/N ,
\end{equation}
for $p\ge5$, since each integer row contains at most two bad residue classes of $b$.

Let $U_k(\cos\theta)=\sin((k+1)\theta)/\sin\theta$, with continuous
endpoint values. Then $\|U_k\|_\infty=k+1$, $U_k(-t)=(-1)^kU_k(t)$
and $\int U_k\,d\mu=0$ for $k\ge1$. On $\F_p^2$ use the displayed equation itself to test good
reduction, without minimizing. Write
$h_{p,k}(a,b)=U_k(t_{p,E_{a,b}})$ when $D\ne0$, and set it to zero
otherwise. This includes $k=0$. Put $e_m(t)=\exp(2\pi i t/m)$.

\begin{lem}[Complete twists]\label{lem:twist}
If $p\ge5$, $a\in\F_p^\times$ and $k\ge1$, then
\[
 \abs{\sum_{b\in\F_p} h_{p,k}(a,b)e_p(vb)}
 \le (1+\one_{v\ne0})(k+1)\sqrt p\qquad(v\in\F_p).
\]
On the smooth locus $h_{p,k}$ is the trace of a lisse sheaf of rank
$k+1$, pure of weight zero. Its middle extension to the affine line
satisfies \cite[Definition~1.2]{FKMS} and has complexity bounded in
terms of $k$ alone, uniformly in $p$ and $a$.
\end{lem}

\begin{proof}
We give the conductor calculation in the method of Michel
\cite[Proposition~1.1]{Michel}, cf.\ \cite[\S5.2]{MichelAb}
and \cite[Lemma~3.3]{BSSV}. Write
$U=\mathbb A^1_b\setminus\{4a^3+27b^2=0\}$, let
$\pi:\mathcal E\to U$ be the smooth projective family, and put
$\mathcal H=R^1\pi_*\overline{\Q}_\lambda$ for a prime $\lambda\ne p$.
Since $p\ge5$ and $a\ne0$, the function
$1728\cdot4a^3/(4a^3+27b^2)$ is nonconstant. Thus the geometric
monodromy group of $\mathcal H$ is $\SL_2$ by
\cite[Example~3.5.4 and Lemma~3.5.5]{Deligne}.

Fix a complex embedding of the coefficient field. Tensor
$\Sym^k\mathcal H$ with the geometrically constant rank-one sheaf on
which geometric Frobenius at $\F_p$ acts by $p^{-k/2}$, taking the
positive square root under this embedding. Denote the result by
$\mathcal F$. At each closed point of degree $f$ on $U$, both
eigenvalues of $\mathcal H$ have absolute value $p^{f/2}$ by Hasse's
theorem over $\F_{p^f}$. Thus $\mathcal F$ is pure of weight zero.
At a rational point the eigenvalues of $\mathcal H$ divided by
$\sqrt p$ are $e^{\pm i\theta}$ with $\cos\theta=t_{p,E}$, giving
trace $U_k(t_{p,E})$ on $\mathcal F$. Its geometric group is
the image of $\SL_2$ on $\Sym^k$. This representation is irreducible
in characteristic zero. Its kernel is trivial for odd $k$ and
$\{\pm1\}$ for even $k\ge2$. In either case the image is connected,
semisimple and nontrivial, hence nonsolvable.

The two finite geometric punctures are simple discriminant zeros with
$c_4=-48a\ne0$. The reduction is multiplicative and tame at both.
At infinity the substitution $b=u^{-6}$, $x=u^{-2}x'$,
$y=u^{-3}y'$ gives $y'^2=x'^3+au^4x'+1$, smooth at $u=0$.
The extension is tame since $p\nmid6$. These tameness assertions
persist under symmetric powers and the constant-field twist.

For the sum in the lemma, tensor $\mathcal F$ on $U$ with the
Artin--Schreier sheaf for $e_p(vb)$. For $v=0$ there are no geometric
coinvariants by nontrivial irreducibility. For $v\ne0$ wild inertia at
infinity acts through a nontrivial scalar character, again excluding
coinvariants. Thus $H_c^2=0$, and $H_c^0=0$ since $U$ is connected
and affine. The compactly supported Euler characteristic of the
constant sheaf on $U$ is $-1$. The only possible Swan conductor is at
infinity, where it is $k+1$ for a nontrivial linear twist and zero
otherwise. Grothendieck--Ogg--Shafarevich gives
$\dim H_c^1=(1+\one_{v\ne0})(k+1)$. The trace formula on $U$ and
\cite[Th\'eor\`eme~3.3.1]{Deligne} prove the estimate with zero values
at the deleted fibres.

Finally, for $i:U\hookrightarrow\mathbb A^1$ take the ordinary
middle extension $\mathcal K=i_*\mathcal F$ of the untwisted sheaf.
At each missing point its stalk consists of inertia invariants.
By \cite[Th\'eor\`eme~1.8.4 and Remarque~1.8.8(1)]{Deligne} these have
integral weights at most zero. Thus $\mathcal K$ is mixed of integral
weights at most zero and generically pure of weight zero, as required
in \cite[Definition~1.2]{FKMS}. Its trace has modulus at most $k+1$.
The quotient $\mathcal K/i_!\mathcal F$ has finite support. Hence
$H_c^1(\mathbb A^1,\mathcal K)$ is a quotient of $H_c^1(U,\mathcal F)$
and $H_c^2$ is unchanged, with cohomology taken over $\overline{\F}_p$.
There are no punctual sections of $\mathcal K$, so $H_c^0=0$ as well.
By the calculation at $v=0$ the sum of the compactly supported Betti
numbers is at most $k+1$. The complexity for the standard embedding
$\mathbb A^1\hookrightarrow\mathbb P^1$ is therefore $k+1$ by
\cite[Theorem~7.3(1)]{QST}.
\end{proof}

\section{Two primes on the unrestricted box}\label{sec:pairs}

\begin{prop}[Joint vertical law]\label{prop:joint}
Fix $0<\delta<2/3$ and $Y\to\infty$. Uniformly for distinct primes
$p,q\in[Y,X^{2/3-\delta}]$ and intervals $I,J\subset[-1,1]$,
\[
 \frac1L\#\{(a,b)\in\B:(pq,D)=1,\
 t_{p,E_{a,b}}\in I,\ t_{q,E_{a,b}}\in J\}
       =\mu(I)\mu(J)+o(1).
\]
The same assertion for one prime holds with main term $\mu(I)$.
The equations in these counts need not be primitive.
\end{prop}

Enlarging the range, take $0<\delta\le1/12$. Assume $Y\ge5$,
put $\eta=\delta/4$ and $M=pq$. For fixed $k,j\ge1$ we prove
\begin{equation}\label{eq:pair}
 \frac1L\sum_{(a,b)\in\B}h_{p,k}(a,b)h_{q,j}(a,b)=o(1).
\end{equation}
Constants in this section may depend on $k,j,\delta$.

\subsection{Small products and single primes}
If a periodic function of period $m$ has unnormalized additive Fourier
coefficients $\ll\sqrt m$, then its average over $N$ consecutive
integers is
\begin{equation}\label{eq:completion}
 \ll m^{-1/2}+\sqrt m\log(2m)/N .
\end{equation}
Indeed the zero frequency contributes $O(m^{-1/2})$ and the geometric
sums at $1\le v<m$ are bounded by $\min(N,m/(2\min(v,m-v)))$.
For $p\nmid a$ Lemma~\ref{lem:twist} applies directly to the $p$-row. The
rows $p\mid a$ cost $O(1/p+1/A)$, so the single-prime moments tend uniformly
to zero. For $(a,M)=1$, the Fourier sum modulo $M$ with frequency $v$
factors by the Chinese remainder theorem into sums of frequencies
$vq^{-1}\bmod p$ and $vp^{-1}\bmod q$, respectively. Both bounds in
Lemma~\ref{lem:twist} are uniform in the frequency, so the product
is $O(\sqrt M)$.
If $M<X^{1-\eta/2}$, the right side of \eqref{eq:completion} is
$O(1/Y+X^{-\eta/4}\log X)$, and the omitted rows cost $O(1/Y+1/A)$.
This proves \eqref{eq:pair} in this range.

\subsection{Large products and quadratic twists}
Now assume
\begin{equation}\label{eq:large}
 X^{1-\eta/2}\le M\le X^{4/3-2\delta},\qquad
 \min(p,q)\ge X^{1/3+\delta-\eta/2}.
\end{equation}
The lower bound on each prime follows by division. Omit $(a,M)>1$
and $b=0$ at cost $O(1/Y+1/A+1/N)$. Split the remaining $a$ by their
square classes at $p,q$. For each nonempty class $\mathcal A$ choose
$a_0\in\mathcal A$. Combining a square root of $a/a_0$ at each prime
gives a unit $t_a$ with
$a\equiv a_0t_a^2\bmod M$. For $(r,d)=(p,k)$ or $(q,j)$, we have
\[
 h_{r,d}(a,b)=\chi_r(t_a)^d h_{r,d}(a_0,t_a^{-3}b),
\]
where $\chi_r$ is the quadratic character. Substituting $x=t_a x'$
in $-\sum_x\chi_r(x^3+ax+b)$ extracts the factor $\chi_r(t_a^3)$
from the trace. Since $D(a,b)=t_a^6 D(a_0,t_a^{-3}b)$ in $\F_r$,
the identity holds on the deleted fibres as well.
The sign follows from the parity of $U_d$ and is independent of $b$.

Put $K_p(z)=h_{p,k}(a_0,z)$, $K_q(z)=h_{q,j}(a_0,z)$ and
$K(z)=K_p(z\bmod p)K_q(z\bmod q)$. We keep the zero extensions
throughout. Treat positive and negative $b$ separately. It remains
to prove, for $m_a=\pm t_a^{-3}$ with one fixed choice of sign,
\begin{equation}\label{eq:typeI}
 S=\sum_{a\in\mathcal A}\alpha_a\sum_{n=1}^{B} K(m_an)=o(AB),
       \qquad |\alpha_a|\le1 .
\end{equation}
In our application $\alpha_a=\chi_p(t_a)^k\chi_q(t_a)^j$.
Every $m_a$ occurs at most nine times. There are at most three cube roots
in each field, $t_a$ determines $a\bmod M$, and $2A<M$.

\subsection{A complete moment modulo two primes}\label{sec:moment}
Choose an even $\ell\ge2$ with $4/(3\ell)<\delta/2$, put
$V=\lceil M^{1/\ell}\rceil$ and write $\mathcal V=[V,2V)\cap\Z$.
Then $V\ll X^{4/(3\ell)}$ and $2V<\min(p,q)$ for large $X$ by
\eqref{eq:large}. We claim
\begin{equation}\label{eq:moment}
 \sum_{r\bmod M}\sum_{s\in(\Z/M\Z)^\times}
 \abs{\sum_{v\in\mathcal V} K(s(r+v))}^{2\ell}
       \ll M V^{2\ell}.
\end{equation}
For $t=p,q$, a function $J:\F_t\to\C$ and an ordered tuple
$\mathbf v\in\mathcal V^{2\ell}$, allowing repetitions, put
\[
 C_t(J;\mathbf v)=
 \sum_{\substack{x\in\F_t\\y\in\F_t^\times}}
 \prod_{i=1}^{\ell}J(y(x+v_i))
                 \overline{J(y(x+v_{i+\ell}))}.
\]
By the Chinese remainder theorem, $r$ ranges over all pairs of field
elements and $s$ over pairs of nonzero elements. Thus the left side
of \eqref{eq:moment} expands as
$\sum_{\mathbf v\in\mathcal V^{2\ell}} C_p(K_p;\mathbf v)C_q(K_q;\mathbf v)$
with the same tuple at both primes.

\emph{Application of the geometric theorem.}
Let $\widetilde K_t$ be the middle-extension trace of
Lemma~\ref{lem:twist} for $a_0$ and the corresponding degree.
We apply \cite[Proposition~1.6]{FKMS}, the $c=1$, even-$\ell$ case
of \cite[Proposition~9.2(1)]{FKMS}. Its $\Sigma_I$ is precisely
$C_t(\widetilde K_t;\mathbf v)$ with the tuple reduced modulo $t$.
The lemma verifies irreducibility, nonsolvability, the weight
conditions and the uniform complexity bound. The prime threshold
depends only on the fixed degrees and $\ell$, so \eqref{eq:large}
puts both primes above it for large $X$. We use only the complete
correlation theorem over each field.

We obtain varieties $W_t'\subset W_t\subset\mathbb A^{2\ell}_{\F_t}$
of uniformly bounded degree with $\dim W_t'\le\ell$ and
$\dim W_t\le3\ell/2$. For our zero extensions this gives
\[
 |C_t(K_t;\mathbf v)|\ll
 \begin{cases}
 t&\mathbf v\bmod t\notin W_t,\\
 t^{3/2}&\mathbf v\bmod t\in W_t\setminus W_t',\\
 t^2&\mathbf v\bmod t\in W_t'.
 \end{cases}
\]
Indeed, for fixed $y\ne0$ and $i$, at most two $x$ send $y(x+v_i)$
to a deleted point. Changing the kernel affects at most
$4\ell(t-1)$ summands, each bounded in terms of the degree and $\ell$.
The resulting $O(t)$ error fits even the first bound.

\emph{Counting the exceptional tuples.}
We use the following degree variant of \cite[Lemma~2.1]{FKMS}.
If $W\subset\mathbb A^n_F$ has dimension $d$ and total degree $D_W$
and $S\subset F$ is finite and nonempty, then
$\#(W\cap S^n)\le D_W |S|^d$.
Work over the algebraic closure and sum over irreducible components,
using the sum of their degrees as in \cite[\S2]{FKMS}. Dimension zero
is immediate. On each positive-dimensional component choose a
nonconstant coordinate. Slicing at each of its $|S|$ possible values
lowers the dimension by at least one, and the sum of degrees in
each slice is at most the degree of the component by B\'ezout.
Induction gives the bound.

Reduction of $\mathcal V$ is injective in both fields. Take
$\mathcal W$ to be the union in $\mathcal V^{2\ell}$ of the inverse
images of $W_p$ and $W_q$, and define $\mathcal W'$ similarly.
Then $\#\mathcal W\ll V^{3\ell/2}$ and $\#\mathcal W'\ll V^\ell$.
Outside $\mathcal W$ the product is $O(M)$, outside $\mathcal W'$
it is $O(M^{3/2})$, and everywhere it is $O(M^2)$. Thus
\[
 \sum_{\mathbf v\in\mathcal V^{2\ell}}
 |C_p(K_p;\mathbf v) C_q(K_q;\mathbf v)|
 \ll M V^{2\ell}+M^{3/2}V^{3\ell/2}+M^2V^\ell
 \ll M V^{2\ell}
\]
since $M\le V^\ell$. This proves \eqref{eq:moment} without any
independence assumption on the two sets of exceptional tuples.

\subsection{Shifts and collisions}
Set $U=\lfloor B X^{-\eta}/V\rfloor$ and
$\UU=\{1\le u\le U:(u,M)=1\}$. Since
$BX^{-\eta}/V\gg X^{1/2-\eta-4/(3\ell)}\to\infty$, we have
$U\asymp BX^{-\eta}/V$ and $\#\UU\ge U(1-1/p-1/q)\gg U$.
Also $UB\le B^2X^{-\eta}\le X^{1-\eta}/27<M$.
Translating the $n$-interval by $uv$ changes at most $2uv$ terms
per row. As $uv\le 2UV\le 2BX^{-\eta}$, the cost is $O(ABX^{-\eta})$
uniformly. Average over $u\in\UU$, $v\in\mathcal V$ and group
$(a,n,u)\in\mathcal A\times[1,B]\times\UU$ by
\[
 r=n/u\bmod M,\qquad s=um_a\bmod M .
\]
Let $\nu(r,s)$ be their multiplicity and
$G(r,s)=|\sum_{v\in\mathcal V} K(s(r+v))|$. Since
$m_a(n+uv)\equiv s(r+v)\pmod M$, summing over $v$ first yields
\[
 |S|\ll ABX^{-\eta}+(UV)^{-1}\sum_{r,s}\nu(r,s)G(r,s).
\]
No invertibility condition is imposed on $n$. With $T=ABU$,
\[
 \sum\nu\ll T,\qquad \sum\nu^2\ll X^\eta T .
\]
Indeed a collision has $n_1u_2=n_2u_1$ as integers since both products
are at most $BU<M$. Fix $a_1,n_1,u_2$. There are at most
$\tau(n_1u_2)\ll_\eta X^\eta$ choices of $n_2,u_1$ by the divisor
bound, since $n_1u_2\le BU\le X$. Then $u_1m_{a_1}=u_2m_{a_2}\bmod M$ leaves at most
nine choices of $a_2$. This proves the second inequality.

H\"older's inequality and \eqref{eq:moment} now give
\begin{align*}
 \left(\frac{\sum\nu G}{TV}\right)^{2\ell}
 &\le \frac{(\sum\nu)^{2\ell-2}\sum\nu^2\sum G^{2\ell}}{(TV)^{2\ell}}
 \ll \frac{X^\eta M}{ABU}\\
 &\ll \frac{X^{2\eta}M V}{AB^2}
 \ll X^{-2\delta+2\eta+4/(3\ell)}\le X^{-\delta}.
\end{align*}
Here $AB^2\asymp X^{4/3}$, which accounts for the exponent $2/3$ in
the prime range. Thus $|S|/(AB)\ll X^{-\eta}+X^{-\delta/(2\ell)}$.
There are at most eight class and sign choices, proving \eqref{eq:pair}.

\begin{proof}[Conclusion of Proposition~\ref{prop:joint}]
Retain pairs good at both primes and give each mass $1/L$. By
\eqref{eq:bad} the total mass tends to one. If just one of $k,j$ is
zero, the single-prime estimate applies after removing the points bad
at the other prime, at cost $o(1)$. Therefore all product moments
$U_k\otimes U_j$ converge uniformly to those of $\mu\otimes\mu$.
Their span is the polynomial algebra. Uniform polynomial approximation
on the square gives convergence for each continuous test. On a fixed
finite grid, continuous majorants and minorants of each rectangle give
convergence for all grid rectangles, since their boundaries have zero
limiting mass. Choose the grid so each coordinate strip has arbitrarily
small limiting mass. Bracketing every rectangle from inside and outside
by grid rectangles proves uniformity in both intervals, including any
endpoint atoms. The one-variable proof is identical.
\end{proof}

\section{From pairwise equidistribution to exceptional primes}
For functions on a finite nonempty set $T$ write
$\langle f,g\rangle_T=|T|^{-1}\sum_{x\in T} f(x)\overline{g(x)}$
and $\|f\|_T^2=\langle f,f\rangle_T$.
We recall a consequence of Bombieri's inequality \cite{Bombieri} and
include the short argument to keep track of the normalization.
\begin{lem}[Gram bound]\label{lem:gram}
Let $F_p$, $p\in\PP$, have $\|F_p\|_T\le D$ and
$|\langle F_p,F_q\rangle_T|\le R$ for $p\ne q$, with $R\ge0$.
Then for any $w$ and $m=\#\PP$,
\begin{equation}\label{eq:gram}
 \sum_{p\in\PP}|\langle w,F_p\rangle_T|^2
 \le (D^2+mR)\|w\|_T^2 .
\end{equation}
\end{lem}
\begin{proof}
Expanding $\|\sum z_p F_p\|_T^2$ bounds it by
$D^2\sum|z_p|^2+R(\sum|z_p|)^2\le(D^2+mR)\sum|z_p|^2$.
Take $z_p=\langle w,F_p\rangle_T$ and apply Cauchy--Schwarz to
$\langle w,\sum z_pF_p\rangle_T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $\mathcal H\subset\E_h(X)$ have $n\ge\rho N_X$ members and put
$T=\B\times\{-1,1\}$. Use the common weight
\[
 w(a,b,d)=\one_{\{(a,b)\in\mathcal H,\ d=s(E_{a,b})\}} .
\]
For each exceptional prime select a witnessing interval $I_p$ and set
\[
 F_p(a,b,d)=\one_{\{p\nmid D,\ d\,t_{p,E_{a,b}}\in I_p\}}-\mu(I_p),
\]
taking the indicator to be zero on bad models. We have $|F_p|\le1$,
$\|w\|_T^2=n/(2L)=:\alpha\gg\rho$, and
$|\langle w,F_p\rangle_T|>\alpha\eps$. For $p\ne q$,
Proposition~\ref{prop:joint} applied to $dI_p,dI_q$ and the symmetry
of $\mu$ give $|\langle F_p,F_q\rangle_T|\le R_X=o(1)$ uniformly.
For $m$ exceptional primes \eqref{eq:gram} gives
$m\alpha^2\eps^2\le (1+mR_X)\alpha$. Once $R_X\le\alpha\eps^2/2$,
this gives $m\le 2/(\alpha\eps^2)$. No equidistribution on the chosen subfamily
was needed in the inner products of the $F_p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Fix a sufficiently large integer $m$ and take any $m$ primes from $\PP_X$, denoting
the selected set by $P$. Write $u_p(a,b)=t_{p,E_{a,b}}$ on good equations
and zero elsewhere. In this proof $X$ may be taken sufficiently large
depending on $m$. Proposition~\ref{prop:joint} gives
$\langle u_p,u_q\rangle_{\B}=o(1)$ for distinct primes, and likewise
for $v_p=h_{p,2}$. Applying \eqref{eq:gram} on $\B$ to the sign array
extended by zero off the family and to the family indicator gives
\begin{equation}\label{eq:second}
 \sum_{p\in P}|\nu_{p,s}(t)|^2\ll 1,\qquad
 \sum_{p\in P}|\nu_{p,1}(U_2)|^2\ll1,
\end{equation}
where $\nu(f)=\int f\,d\nu$. The bounds are absolute once the
off-diagonal entries are at most $1/m$.

Since $U_2(t)=4t^2-1$, equations \eqref{eq:bad}, \eqref{eq:second}
and Cauchy--Schwarz imply
\[
 \frac1{N_X}\sum_{E\in\E_h(X)}\sum_{p\in P}u_p(E)^2
     =\tfrac14\big(m+o(m)+O(\sqrt m)\big)\gg m .
\]
Let $r_p$ be independent random signs and $Z_E=\sum_p r_p u_p(E)$.
Writing $V_E=\sum_p u_p(E)^2\le m$, we have
$\av Z_E^2=V_E$ and $\av Z_E^4\le3V_E^2$. Interpolation between
the first and fourth absolute moments gives
$\av |Z_E|\ge\sqrt{V_E/3}\ge V_E/\sqrt{3m}$.
Consequently for some choice of the $r_p$, taking
$s(E)=\operatorname{sgn}Z_E$ with ties resolved arbitrarily gives
\[
 \sum_{p\in P}|\nu_{p,s}(t)|
 \ge\sum_{p\in P}r_p\nu_{p,s}(t)
 =\frac1{N_X}\sum_E |Z_E|\ge c_0\sqrt m
\]
with $c_0>0$ absolute. The terms below $c_0/(2\sqrt m)$ contribute
at most $c_0\sqrt m/2$. By \eqref{eq:second} and Cauchy--Schwarz,
$\gg m$ terms remain. Integrating the positive and negative tail
probabilities over $[0,1]$ and using symmetry yields
$|\nu_{p,s}(t)|\le2\Delta_{p,s}$. Take
$m=\lfloor(c_0/(8\eps))^2\rfloor$, which is large for small fixed
$\eps$ and is eventually available in $\PP_X$. This gives the claim.
\end{proof}

\section{A quantitative bound by completion}\label{sec:sieve}
We first record the simpler row argument, which uses only the
zero-frequency case of Lemma~\ref{lem:twist}. For a polynomial
$f$ with $\mu(f)=0$, write $h_p(f)$ for $f(t_{p,E_{a,b}})$ on good
models and zero otherwise. For $|w(a,b)|\le1$ independent of $p$ put
$S_p=L^{-1}\sum_{\B}w(a,b)h_p(f)(a,b)$. For $m$ primes in $[Q,2Q]$,
\begin{equation}\label{eq:old}
 \frac1m\sum_p|S_p|^2\ll_f
 \frac{1+Q^2/N}{m}+Q^{-1}+A^{-2}.
\end{equation}

Indeed the $b$-mean is $O_f(p^{-1/2})$ unless $p\mid a$, by expanding
$f$ in the $U_k$. The mean contribution to $S_p$ is thus
$O_f(Q^{-1/2}+A^{-1})$. After subtracting it on each row the normalized
Fourier coefficients $c_{p,a}(v)$ vanish at zero and satisfy
$\sum_v|c_{p,a}(v)|^2\le\|f\|_\infty^2$ by Parseval. At fixed $a$,
write $W_a(\beta)=\sum_{|b|\le B}w(a,b)e^{2\pi i b\beta}$. The nonzero
fractions $v/p$ are distinct and separated on the circle by at least
$1/(4Q^2)$. Cauchy--Schwarz and the additive large sieve \cite{MV} give
\[
 \sum_p\abs{\sum_{1\le v<p}c_{p,a}(v)W_a(v/p)}^2
 \le\|f\|_\infty^2\sum_p\sum_{1\le v<p}|W_a(v/p)|^2
 \ll_f (N+Q^2)N .
\]
Cauchy--Schwarz over $a$ proves \eqref{eq:old}. For the full dyadic
set this gives the condition $Q\log Q=o(N)$ by the prime number
theorem. In fact \cite[Theorem~D]{PM}, applied with denominator bound
$2Q$ and $2Q\le N\le(2Q)^{3/2}$, replaces the sieve term in the full
dyadic mean by
$O((Q/N)(1+\log(1+\log(N/(2Q)))))$. For larger $N$ the classical
estimate suffices. Thus even this route gives convergence for
$Q=o(N)$ on the full dyadic set. To control very sparse sets we use
all the twists in Lemma~\ref{lem:twist}.

\begin{lem}[Row estimate]\label{lem:row}
Let $Y\le p\le Z$ for $p\in\PP$, $\#\PP=m\ge1$. For each row $a$ in
a finite nonempty set $\mathcal R$, suppose $f_{a,p}\colon\F_p\to\R$
satisfies $|f_{a,p}|\le D_0$ and
$\left|\sum_x f_{a,p}(x)e_p(vx)\right|\le C\sqrt p$ for all $v$.
If $|w(a,b)|\le1$, then
\begin{equation}\label{eq:row}
 \frac1m\sum_{p\in\PP}
 \abs{\frac1{|\mathcal R|N}\sum_{a\in\mathcal R}\sum_{|b|\le B}
              w(a,b)f_{a,p}(b)}^2
 \le4\left(\frac{D_0^2}{m}+C^2\left(\frac1Y+\frac ZN\right)\right).
\end{equation}
\end{lem}

\begin{proof}
Fix $a$ and write $f_p=f_{a,p}$. On pairs $0\le i,j<N$ let
$F_p(i,j)=f_p(i-j)$. For distinct $p,q$ the normalized Fourier
coefficients of $f_pf_q$ modulo $M=pq$ are bounded by $C^2/\sqrt M$.
The sum of the Fourier kernels over the frequencies is
\[
 \sum_{v\bmod M}\abs{\sum_{0\le i<N}e_M(vi)}^2
 = M\#\{0\le i,j<N:i\equiv j\bmod M\}\le N(N+M).
\]
These kernels are nonnegative. Fourier inversion therefore gives
\[
 |\langle F_p,F_q\rangle|
 \le C^2(M^{-1/2}+\sqrt M/N)\le C^2(1/Y+Z/N).
\]
For $|b|\le B$ put the weight $w(a,b)$ on the $B+1$ pairs
$(b_++t,(-b)_++t)$, $0\le t\le B$, where $x_+=\max(x,0)$.
Put zero on all remaining pairs. The new weight has norm at most
one and its inner product with $F_p$ is $(B+1)/N$ times the original
row average. Apply Lemma~\ref{lem:gram} and use $N/(B+1)\le2$. The
square of the average over rows is at most the average of the squares.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quant}]
We need bounded polynomial approximations that may vary with the prime.
For any interval $I$, $\sigma=\pm1$ and integer $K\ge1$ there is a
real polynomial $P$ of degree at most $K$ satisfying
\begin{equation}\label{eq:major}
 P\ge\sigma\one_I,\quad
 0\le\mu(P)-\sigma\mu(I)\ll K^{-1},\quad \|P\|_\infty\ll1,\quad
 P-\mu(P)=\sum_{k=1}^K c_kU_k,\quad
 \sum_{k=1}^K(k+1)|c_k|\ll K .
\end{equation}

Indeed, lift under $\theta\mapsto\cos\theta$ on the circle. The inverse
image consists of at most two arcs and the lifted reference density is
$(1-\cos2\theta)/(2\pi)$. Use the degree-$K$ Selberg majorants and
minorants for arcs \cite[\S3]{MS} and symmetrize in $\theta$. The
majorant of the negative indicator is the negative of the minorant.
Use the closure for upper bounds and the interior for lower bounds,
taking limits of slightly enlarged or shrunken arcs if needed. The
nonnegative difference of the two bounds has integral $O(K^{-1})$
with respect to normalized Haar measure, so every Fourier coefficient
of the difference is $O(K^{-1})$. Its degree bounds its supremum by
$O(1)$, which bounds both approximants. Each nonconstant coefficient
of either differs from that of the indicator by $O(K^{-1})$ and hence
is $O(1/j)$ at frequency $1\le j\le K$. Now use
$2\cos(j\theta)=U_j(\cos\theta)-U_{j-2}(\cos\theta)$ with $U_{-1}=0$.
This proves \eqref{eq:major}.

For each $p$ choose an interval and orientation realizing the absolute
discrepancy up to an arbitrary $\xi>0$. Form $P_p$ as in
\eqref{eq:major}, writing $\sigma_p,I_p$ for these choices. Use rows $(a,d)$ with $|a|\le A$ and $d=\pm1$, and
the common weight from the proof of Theorem~\ref{th:main}. Take
$f_{(a,d),p}(b)=P_p(d\,t_{p,E_{a,b}})-\mu(P_p)$ on good models with
$p\nmid a$. On the at most two singular residue classes of such a row,
put $f_{(a,d),p}=-\sigma_p\mu(I_p)$. Set the entire row to zero if
$p\mid a$. These functions satisfy Lemma~\ref{lem:row} with
$D_0\ll1$ and $C\ll K$ by parity and Lemma~\ref{lem:twist}, since
the singular correction costs at most two in each complete sum. Let $S_p'$ denote the normalized sum in
\eqref{eq:row}. For a subfamily of $n\ge\rho N_X$ curves,
\[
 \Delta_{p,s}\le \xi+\frac{2L}{n}|S_p'|
     +O\left(K^{-1}+\rho^{-1}(1/Y+1/A)\right).
\]
Indeed, on good models the centered polynomial dominates the oriented
centered indicator up to $O(K^{-1})$. The singular correction is exact, and
the omitted rows cost $O(\rho^{-1}(1/Y+1/A))$.
Taking root mean squares and letting $\xi\downarrow0$ gives
\[
 \left(\frac1m\sum_{p\in\PP}\Delta_{p,s}^2\right)^{1/2}
 \ll \rho^{-1}\left(m^{-1/2}+K\sqrt{1/Y+Z/N}
          +K^{-1}+1/Y+1/A\right).
\]
If $H=1/Y+Z/N\le1$, choose $K=\lceil H^{-1/4}\rceil$. For $H>1$
the trivial estimate $\Delta_{p,s}\le1$ suffices.
\end{proof}

\section{An elementary first-moment estimate}\label{sec:first}

Put $g_p(a,b)=\one_{p\nmid a}h_{p,1}(a,b)$.
For primes $p,q\ge5$ with $p\ne q$, set $G_p=g_p$ and $G_{pq}=g_pg_q$.
For $M=p$ or $pq$ we have
\begin{equation}\label{eq:linear}
 \frac1L\abs{\sum_{(a,b)\in\B}G_M(a,b)}
 \ll M^{-1/4}+\frac{M^{3/4}\log(2N)}{N}.
\end{equation}
This tends to zero uniformly for $Y\le M\le X^{2/3-\delta}$ as $Y\to\infty$.

Fix $a$. Let $A_b$ count affine points over $\F_p$ and put $u_b=(p-A_b)/\sqrt p$.
Each $(x,y)$ determines one $b$, so $\sum_b u_b=0$. For $v\ne0$ we get
\[
 \sum_b u_b e_p(-vb)=-p^{-1/2}
 \sum_x e_p(v(x^3+ax))\sum_y e_p(-vy^2).
\]
Differencing and orthogonality give modulus $\sqrt p$ for the quadratic
sum. In the squared modulus of the cubic sum, the zero shift contributes
$p$ and each other shift gives a quadratic sum of modulus $\sqrt p$.
Removing singular fibres costs at most $2\sqrt p$ since $0\le A_b\le2p$.
Thus the normalized Fourier coefficients of $g_p$ are $O(p^{-1/4})$,
and those of $G_M$ are $O(M^{-1/4})$ by the Chinese remainder theorem.
For the nonzero frequencies, summing $\min(N,M/v)$ over $1\le v\le M/2$
gives $O(M\log(2N))$ by splitting at $M/N$. Adding the zero mode and
averaging the rows proves \eqref{eq:linear}.

\clearpage
\section{Two reductions for the formal proof}\label{sec:reductions}

\subsection{A cutoff for complete twists}
Fix $a\ne0$ in $\F_p$ and write $\chi$ for the quadratic character.
We claim that
\begin{equation}\label{eq:exactsecond}
 \sum_b h_{p,2}(a,b)=-\chi(-3)-\frac{1+\chi(-a/3)}p .
\end{equation}
Indeed, put $f(x)=x^3+ax$, $d_b=-\sum_x\chi(f(x)+b)$ and
$c=1+\chi(-a/3)$. The equation $f(x)=f(y)$ is the union of the diagonal
and the conic $x^2+xy+y^2=-a$. The conic has $p-\chi(-3)$ points by
summing $1+\chi(-3x^2-4a)$ over $x$, and meets the diagonal in $c$
points. Here we use $\sum_x\chi(x^2-u)=-1$ for $u\ne0$, obtained by
counting $(x-y)(x+y)=u$. The same identity gives
$\sum_b\chi(b+s)\chi(b+t)=p\one_{s=t}-1$. Hence
$\sum_b d_b^2=p(p-\chi(-3)-c)$. On each of the $c$ singular fibres
the cubic factors as $(x-r)^2(x+2r)$ with $r\ne0$, so $d_b^2=1$.
Summing $d_b^2/p-1$ on the remaining fibres proves \eqref{eq:exactsecond}.

Write $t=d_b/(2\sqrt p)$ on a smooth fibre. Hasse's inequality and
the nonsquareness of $4p$ give $4p-d_b^2\ge3$ by reduction modulo four.
The recurrence preserves
$(U_{k+1}-tU_k)^2+(1-t^2)U_k^2=1$. Thus $|U_k|\le2\sqrt{p/3}$
and $(1-t^2)|U_k|\le1$. Since $4t^2=U_2+1$, we obtain
\[
 \sum_b |h_{p,k}(a,b)|\le p+\tfrac12\sqrt{p/3}\,(p+1).
\]
Consequently the bound $2(k+1)\sqrt p$ holds at every frequency
when $k+1\ge(p+1)/(4\sqrt3)+\sqrt p/2$. For $k=1$ the deletion
cost in Section~\ref{sec:first} is at most $2/\sqrt p$. At nonzero
frequencies this gives $\sqrt{p+p\sqrt p}+2/\sqrt p\le4\sqrt p$ for
$5\le p\le211$. Indeed, after division by $\sqrt p$ the two terms
are at most $3.6$ and $0.4$ for $p\le100$, and at most $3.98$ and
$0.02$ for $100\le p\le211$.

\subsection{A proof using only local correlations}
For each fixed positive degree and even $\ell\ge2$, consider the
following hypothesis for all sufficiently large $p$. On every grid
$[V,2V)^{2\ell}$ with $2V<p$, the correlation $C_p(K_p;\mathbf v)$ of
Section~\ref{sec:moment} is $O(p)$ outside $O(V^{3\ell/2})$ tuples
and $O(p^{3/2})$ outside $O(V^\ell)$ tuples. The constants may depend
only on the degree and $\ell$. The bound $O(p^2)$ holds everywhere
by Hasse's inequality. It suffices to take the
zero extensions at $a=1$ and at one nonsquare per prime. Indeed,
changing $a$ within its square class permutes the multiplier $y$ in
$C_p$, and the sign disappears. The passage from the middle extension to these rows was
proved in Section~\ref{sec:moment}.

To deduce Proposition~\ref{prop:joint} from this hypothesis alone, first
consider $X^{4/5}\le M\le X$. Take $\ell=200$, $V=\lceil X^{1/100}\rceil$
and $U=\lfloor X^{1/4}\rfloor$. Both primes are at least $X^{2/15}$.
We have $V^\ell\ge M$, $BU<M$ and $UV=o(B)$. The collision bound
with divisor loss $X^{1/24}$ now gives $X^{1/24}M/(ABU)\ll X^{-1/24}$.
For $M\ge X$ the argument of Section~\ref{sec:pairs} applies directly.

For $M\le X^{4/5}$ take $U=1$, $\ell=100$, $V=\lceil M^{1/100}\rceil$.
This includes $M=p$ by adjoining the constant function $1$ modulo $1$.
For each prime factor $t>2V$ the hypothesis applies eventually since
$t\ge Y$. At a factor $t\le2V$ the trivial bound $O(t^2)$ is $O(Vt)$.
Allowing this loss at both factors costs $O(V^2)$ in \eqref{eq:moment}.
The multiplicity of $(n,m_a)\bmod M$ is $O((1+A/M)(1+B/M))$
by counting representatives of each residue and using the cube-root
bound. Hence $\sum\nu^2\le(\max\nu)\sum\nu$ with $\sum\nu\ll AB$.
The $2\ell$-th power of the normalized shifted sum is therefore
\[
 \ll V^2\left(\frac1M+\frac1A+\frac1B+\frac M{AB}\right)
 \ll M^{1/50-1/24}=o(1),
\]
since $A\gg M^{5/12}$ and $B\gg M^{5/8}$. The shift cost is $O(V/B)$.
This proves the claimed reduction over the entire range.

\clearpage
\section*{Methodology and scope of formal verification}
The initial AI-assisted working note records a Gemini Neon review of
the rowwise argument. \mbox{OpenAI} Codex (GPT-6) assisted with the literature
search, arguments in Sections~\ref{sec:pairs}--\ref{sec:reductions},
proof checking, numerical tests, writing and Lean formalization.
Separate Codex reviews checked the geometric hypotheses, the shift
argument and related work.
The earlier review covered neither the extended range nor sharpness.

The ancillary tests check the moment expansion and collision bound
exactly on three prime pairs. They do not prove the asymptotic estimates.

The Lean~4 project uses integer heights and affine point counts.
It connects these counts to the proof of Hasse's inequality in
\href{https://github.com/facebookresearch/atlas-lean/tree/97ec02d03393309886ba140f7e76d8f2a7438b6f}{Atlas}.
It verifies the first-moment estimate in Section~\ref{sec:first},
\eqref{eq:exactsecond}, the rank cutoff, the quadratic-twist identity and
qualitative one-sided interval approximation. The last step uses
continuous ramps and a finite subcover to obtain a common degree.
This gives no effective dependence on the tolerance.

For Theorem~\ref{th:main}, the declaration
\texttt{exceptional\_from\_two\_rows} in \texttt{TwoCorrelations.lean}
uses the local hypothesis in Section~\ref{sec:reductions}.
Lean verifies the passage to composite moduli, the shift estimates in
all three ranges, the uniform joint law and the exceptional-prime
bound in the integer model. The local correlation bounds and counts
of exceptional tuples remain unproved in Lean. This proof route
does not require the complete twists of Lemma~\ref{lem:twist}.
The separate formalization of those twists leaves low ranks open.
The main results therefore have partial formal verification.


\begin{thebibliography}{99}
\bibitem{BZ} S.~Baier and L.~Zhao, The Sato--Tate conjecture on average for small angles,
\emph{Trans. Amer. Math. Soc.} \textbf{361} (2009), 1811--1832. \arxiv{math/0608318}.
\bibitem{BP} S.~Baier and N.~Prabhu, Moments of the error term in the Sato--Tate law
for elliptic curves, \arxiv{1705.09229v4} (2018).
\bibitem{BS} W.~D.~Banks and I.~E.~Shparlinski, Sato--Tate, cyclicity, and divisibility
statistics on average for elliptic curves of small height, \arxiv{math/0609144}.
\bibitem{Bombieri} E.~Bombieri, A note on the large sieve,
\emph{Acta Arith.} \textbf{18} (1971), 401--404.
\bibitem{BSSV} R.~de la Bret\`eche, M.~Sha, I.~E.~Shparlinski and J.~F.~Voloch,
The Sato--Tate distribution in thin parametric families of elliptic curves,
\arxiv{1509.03009v4} (2018).
\bibitem{CJ} P.~J.~Cho and K.~Jeong, On the distribution of analytic ranks of
elliptic curves, \arxiv{2003.09102v2} (2020).
\bibitem{Deligne} P.~Deligne, La conjecture de Weil II,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{52} (1980), 137--252.
\bibitem{FKMS} \'E.~Fouvry, E.~Kowalski, P.~Michel and W.~Sawin,
Bilinear forms with trace functions, \arxiv{2511.09459v4} (2026).
\bibitem{JOY} K.~Jeong, G.~Oh and M.~Yang, Lower-order bias in the vertical
Sato--Tate distribution and murmurations, \arxiv{2612.40794v1} (2026).
\bibitem{Michel} P.~Michel, Rang moyen de familles de courbes elliptiques
et lois de Sato--Tate, \emph{Monatsh. Math.} \textbf{120} (1995), 127--136.
\bibitem{MichelAb} P.~Michel, Rang moyen de familles de vari\'et\'es ab\'eliennes,
\emph{J. Algebraic Geom.} \textbf{6} (1997), 201--234.
\bibitem{MV} H.~L.~Montgomery and R.~C.~Vaughan, The large sieve,
\emph{Mathematika} \textbf{20} (1973), 119--134.
\bibitem{MS} M.~R.~Murty and K.~Sinha, Effective equidistribution of eigenvalues
of Hecke operators, \emph{J. Number Theory} \textbf{129} (2009), 681--714.
\bibitem{PST} S.~Pai, K.~Sinha and N.~Thakkar, Central limit theorems for
Frobenius angles of elliptic curves and related families, \arxiv{2611.16550v2} (2026).
\bibitem{PM} S.~Pineda Montoya, Squarefree Frobenius traces in the family
of integral $j$-invariants, \hexpre{2612.01882v1} (2026).
\bibitem{Pouly} B.~Pouly, Primes in arbitrary residue classes to moduli
with prescribed divisors, \hexpre{2612.04742v1} (2026).
\bibitem{QST} W.~Sawin, A.~Forey, J.~Fres\'an and E.~Kowalski,
Quantitative sheaf theory, \arxiv{2101.00635v4} (2022).
\bibitem{Xi} P.~Xi, Bilinear forms with trace functions over arbitrary
sets, and applications to Sato--Tate, \arxiv{2211.14702v3} (2023).
\end{thebibliography}
\end{document}